\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb}
\usepackage[a4paper,textwidth=155mm,textheight=248mm,centering,headsep=7mm]{geometry}
\usepackage[unicode,colorlinks=true,linkcolor=black,citecolor=black,urlcolor=blue,
 pdfauthor={Shuaipu Cheng},pdftitle={Boundary fluctuations and Brownian motion in a translated graph sieve}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\ar}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:#1}}
\allowdisplaybreaks[1]
\title[Fluctuations in a box sieve]{Boundary fluctuations and Brownian motion in a translated graph sieve}
\author{Shuaipu Cheng}
\address{Wuhan University}
\email{2025202010032@whu.edu.cn}
\date{}
\begin{document}
\begin{abstract}
For each prime $p$ remove a uniformly translated copy of the graph of
a function from $\mathbb F_p^2$ to $\mathbb F_p$ whose nonzero
directional differences are balanced. The graph $z=xy$ is an example.
We count the survivors in a cube of side $H$ as the prime cutoff $W$
increases. After division by the sieve density and centering, the
fluctuations on the scale $H^2$ have two components. The first depends
on the residues of $H$ and has a convergent Fourier expansion. The
second converges to an independent Brownian motion on the time scale
$1/(H\prod_{p\le W}(1-1/p))$. We prove a variance estimate uniform
in the cutoff. For $z=xy$, two choices of the limiting residues give,
respectively, zero and a bounded nonconstant random Euler product
minus one as the initial value of the limiting process. At a single fixed
residue profile, varying the local graphs yields a continuum of laws
with identical variance.
\end{abstract}
\maketitle

\newcommand{\bsF}{\mathbb F}
\newcommand{\bsE}{\mathbb E}
\newcommand{\bsP}{\mathbb P}
\newcommand{\bsV}{\operatorname{Var}}
\newcommand{\bsI}{\mathbf 1}
\newcommand{\bsA}{\mathcal A}
\section{A sieve by translated graphs}

For each prime $p$ fix a function $f_p:\bsF_p^2\to\bsF_p$ such that
\begin{equation}\label{bs-pn}
 \#\{v\in\bsF_p^2:f_p(v+h)-f_p(v)=s\}=p
 \qquad (0\ne h\in\bsF_p^2,\ s\in\bsF_p).
\end{equation}
Such functions are called perfect nonlinear. For $f_p(x,y)=xy$
the difference is a nonconstant affine linear form, including at $p=2$.
Let $U_p$ be independent and uniform on $\bsF_p^3$ and put
$\Gamma_p=\{(v,f_p(v)):v\in\bsF_p^2\}$. For integer $H\ge2$ and
real $W\ge2$ write
\[
 I_H=\{0,\ldots,H-1\},\qquad
 C_H(W)=\#\{x\in I_H^3:x+U_p\notin\Gamma_p\ \text{for all }p\le W\}.
\]
Here and below the letter $p$ in a product or a sieve condition denotes
a prime. This distribution at a fixed cutoff is obtained by translating
one cube uniformly modulo $P(W)=\prod_{p\le W}p$. Our coupling across
cutoffs keeps all previously used translations. Define
\[
 \delta(W)=\prod_{p\le W}(1-1/p),\quad
 X_H(W)=\frac{C_H(W)-H^3\delta(W)}{H^2\delta(W)},\quad
 t_H(W)=\frac{1}{H\delta(W)} .
\]
Each point survives with probability $\delta(W)$. In particular
$X_H(W)$ is centered and is a martingale as the primes are revealed.

Consider the space $\bsA=\prod_p\bsF_p$. For $\alpha\in\bsA$ and
squarefree $q$ let $\alpha_q\in I_q$ be the Chinese remainder
representative. Denote the residue vector of $H$ by $[H]$.
Writing $e(u)=\exp(2\pi i u)$, set
\[
 D_m(u)=\sum_{j=0}^{m-1}e(ju),\quad
 B_q(m)=\sum_{a\bmod q}^{*}|D_m(a/q)|^2,\quad
 V(\alpha)=\sum_{\substack{q>1\\q\ \mathrm{squarefree}}}
 \frac{B_q(\alpha_q)}{q^2\varphi(q)^2}.
\]
The star denotes units and $D_0=0$. Our first result holds with
an absolute implied constant.
\begin{theorem}\label{bs-var}
For every family satisfying \eqref{bs-pn},
\[
 \bsV X_H(W)=V([H])+t_H(W)
       + O\!\left(\frac{\log(2H)}{H}+\frac1W\right).
\]
The function $V$ is continuous and bounded, and vanishes precisely
at the zero vector.
\end{theorem}

For a process starting at the end of the small-prime range, let
$Y=H^8$, $t_0=t_H(Y)$ and define
\[
 w_H(t)=\max\big(\{Y\}\cup\{p>Y:t_H(p)\le t\}\big)
 \qquad(t\ge0).
\]
By Mertens' product theorem $t_H(W)\sim e^\gamma\log W/H$ as
$W\to\infty$, where $\gamma$ is Euler's constant. In particular this
maximum exists and $t_0\to0$. Freezing the process at $Y$ for
$t<t_0$ allows the small primes to determine an initial value.
\begin{theorem}\label{bs-bm}
Suppose $H\to\infty$ along a sequence on which $[H]\to\alpha$,
meaning eventual agreement at each fixed prime. On each $[0,T]$,
in the Skorokhod $J_1$ topology,
\[
 \big(X_H(w_H(t))\big)_{0\le t\le T}
    \ \Longrightarrow\ (Z_\alpha+B(t))_{0\le t\le T}.
\]
Here $Z_\alpha$ is the centered random variable in \eqref{bs-Z}
with variance $V(\alpha)$, and $B$ is a standard Brownian motion
independent of $Z_\alpha$.
\end{theorem}
All $\alpha$ occur by the Chinese remainder theorem. For example, if
$H$ is a growing primorial, the starting value tends to zero. Adding
one to every such $H$ gives a nonconstant starting value, explicitly
evaluated in Section~\ref{bs-ex}. Both choices give the same Brownian
increments. The scale $\log W\asymp H$ puts a fluctuation arising
from incomplete periods and a fluctuation from sparse independent
deletions on equal terms.

\subsection*{Precedents and scope}
A motivating example of a box sieve is the deterministic estimate
in \cite{bs-upstream,bs-lean}. The author's contribution as
\texttt{csp233} in \cite{bs-lean} is a Lean proof of an upper
bound for arbitrary local forbidden sets of total density at most
$10\log\log W$, valid for every translate when the side is at least
$W^{\lceil(\log\log W)^2\rceil}$ and $W$ is sufficiently large.
The present theorems impose \eqref{bs-pn}, sample the translation, and
allow even exponentially large cutoffs in the process limit. They are
proved here independently of that formalization. The earlier file
uses the project's box Chinese remainder theorem and weighted
Bonferroni inequality.

There is a close precedent for the dependence on $[H]$.
For coprime pairs in translated squares, Sugita and Takanobu
\cite[Theorems 6 and 7]{bs-st} already used the residues of the side
length modulo all primes to parametrize limit points and identified
the zero profile. See also Fern\'andez and Fern\'andez \cite{bs-ff}
for the fixed-side distribution and Ji \cite{bs-ji} for a normal
limit in translated disks. The coprimality sieve deletes a proportion
$p^{-2}$ at $p$, so its infinite product density is positive.
Our graph sieve deletes $p^{-1}$, and the decay of its density makes
the additional fluctuation from the moving cutoff visible.

For one-dimensional sieves, Banks, Ford and Tao \cite{bs-bft} study
a random prime model obtained by deleting one random class at each
prime. Gorodetsky \cite{bs-gor} studies variance for integers free of
small prime factors in short intervals. Pouly \cite{bs-pou} gives
a two-parameter Brownian sheet limit for sifted integers, including
a result under the generalized Riemann hypothesis for a random
reduced progression with power cutoffs in the progression length.
Our probability space uses complete periods, and the geometry of the
forbidden graph singles out one coordinate. Our contribution is the
explicit initial law for these graphs, its uniform variance
decomposition and its joint limit with the cutoff process. Both the
flat Fourier spectrum of perfect nonlinear maps \cite{bs-poin}
and the probability tools used below are classical.

\section{The coordinate projection}

Define
\[
 g_p(x)=\frac{\bsI_{\{x\notin\Gamma_p\}}}{1-1/p},\qquad
 \widehat g_p(a)=p^{-3}\sum_{x\in\bsF_p^3}g_p(x)e(-a\cdot x/p).
\]
The coefficient at zero is $1$. For $a=(b,c)\ne0$, where
$b\in\bsF_p^2$, we have
\begin{equation}\label{bs-flat}
 |\widehat g_p(b,c)|=
 \begin{cases}0& c=0,\\
 1/(p(p-1))& c\ne0 .
 \end{cases}
\end{equation}
Indeed, the graph sum is
$\sum_v e(-(b\cdot v+cf_p(v))/p)$. If $c=0$ it vanishes for
$b\ne0$. Otherwise its modulus squared is $p^2$, as grouping the
pairs by their difference $h$ leaves only $h=0$ by \eqref{bs-pn}.
Normalizing the graph sum gives \eqref{bs-flat}.

Write $U_q$ for the coordinatewise Chinese remainder combination
of the $U_p$ for $p\mid q$, using $U_{q,3}$ for its third coordinate.
For $a\in(\mathbb Z/q\mathbb Z)^3$ with $(a_3,q)=1$, define
\[
 c_q(a)=\prod_{p\mid q}\widehat g_p\big((q/p)^{-1}a\bmod p\big),
 \qquad |c_q(a)|=\frac1{q\varphi(q)} .
\]
Expanding $\prod_{p\le W}g_p(x+U_p)$ and collecting nonconstant
local factors according to the product $q$ of their primes yields
\[
 X_H(W)=\frac1{H^2}\sum_{\substack{q\mid P(W)\\q>1}}
 \ \sum_{\substack{a\bmod q\\(a_3,q)=1}}
 c_q(a)e(a\cdot U_q/q)\prod_{i=1}^3 D_H(a_i/q).
\]
Indeed, $e(a\cdot U_q/q)$ factors into local characters with
frequencies $(q/p)^{-1}a$ modulo $p$. The indicated frequencies are
distinct on the product space, since the third coordinate detects
the full denominator. Orthogonality gives
\begin{equation}\label{bs-exact}
 \bsV X_H(W)=\sum_{\substack{q\mid P(W)\\q>1}}
 \frac{A_q(H)^2 B_q(H)}{q^2\varphi(q)^2},
 \qquad A_q(H)=H^{-2}\sum_{a\bmod q}|D_H(a/q)|^2 .
\end{equation}

Conditioning on all the $U_{p,3}$ keeps exactly $a_1=a_2=0$.
At those frequencies the two factors $D_H(0)$ cancel $H^2$, and
the last factor sees only the remainder $H\bmod q$. Thus the
conditional mean is the restriction to $q\mid P(W)$ of the series
\begin{equation}\label{bs-Z}
 Z_\alpha=\sum_{\substack{q>1\\q\ \mathrm{squarefree}}}
  \ \sum_{a\bmod q}^* c_q(0,0,a)e(aU_{q,3}/q)D_{\alpha_q}(a/q)
\end{equation}
with $\alpha=[H]$.

To justify this definition, write $r=H\bmod q$ in $I_q$. Counting
pairs congruent modulo $q$ gives
\[
 A_q(H)=1+r(q-r)/H^2,\qquad B_q(H)\le r(q-r)\quad(q>1).
\]
The inequality follows by discarding the zero frequency. We use
\begin{equation}\label{bs-phi}
 \sum_{q\le x}(q/\varphi(q))^2\ll x,\qquad
 \sum_{q>x}\varphi(q)^{-2}\ll 1/x \quad(x\ge1).
\end{equation}
Indeed, expand the factors $1+d_p=(1-1/p)^{-2}$ over the primes
dividing $q$, with $0<d_p\ll1/p$. Summing first over multiples
bounds the first sum by $x\prod_p(1+d_p/p)$, and dyadic summation
gives the second. Hence \eqref{bs-Z} converges in $L^2$ with squared
tail $O(1/x)$ above $x$, uniformly in $\alpha$. The variable is real
by conjugate symmetry, is centered and has variance $V(\alpha)$.
It depends continuously on $\alpha$ in $L^2$ since each finite
truncation does. The term $q=p$ has numerator
$\alpha_p(p-\alpha_p)$, proving the assertion about zeros of $V$.

\begin{lemma}\label{bs-proj}
Uniformly in $H,W$,
\[
 \bsE|X_H(W)-Z_{[H]}|^2\ll \frac{\log(2W)}{H}+\frac1W,\qquad
 |\bsV X_H(W)-V([H])|\le \bsE|X_H(W)-Z_{[H]}|^2 .
\]
\end{lemma}
\begin{proof}
The squared error is the sum of the squared norm of the omitted
axis terms and that of the nonaxis terms in $X_H(W)$. The variance
difference is the difference of these two quantities up to sign.
The omitted terms have $q>W$ and cost $O(1/W)$.
For the nonaxis terms replace $A_q(H)^2$ in \eqref{bs-exact} by
$A_q(H)^2-1$. For $q\le H$ this factor is $O(q^2/H^2)$ and
$B_q(H)\le q^2$. Thus \eqref{bs-phi} gives a total $O(1/H)$.
For $q>H$, $A_q(H)=q/H$ and $B_q(H)\le qH$. The remaining sum is
bounded by
\[
 \frac1H\sum_{q\mid P(W)}\frac q{\varphi(q)^2}
 =\frac1H\prod_{p\le W}\left(1+\frac p{(p-1)^2}\right)
 \ll\frac{\log(2W)}{H}.
\]
The last product differs from $\delta(W)^{-1}$ by a bounded factor
since the ratio of local factors is $1+O(p^{-2})$.
\end{proof}

\section{The effect of the large primes}
Write $\mathcal F_Y=\sigma(U_p:p\le Y)$, $M=C_H(Y)$ and
$r_W=\delta(W)/\delta(Y)$ for $W\ge Y$. The small-prime estimate
gives
\begin{equation}\label{bs-mass}
 \frac{Mt_0}{H^2}=1+\frac{X_H(Y)}{H},\qquad
 \bsE X_H(Y)^2\ll1 .
\end{equation}

\begin{lemma}\label{bs-thin}
On an extension of the probability space one can take a sequence
of independent uniforms $V_i$ on $(0,1)$, independent of
$\mathcal F_Y$, such that
\[
 \bsP\left(C_H(W)=\sum_{i=1}^M\bsI_{\{V_i<r_W\}}
                \ \text{for every }W\ge Y\right)
 \ge 1-O(H^6/Y).
\]
Moreover, for each $W\ge Y$,
\begin{equation}\label{bs-second}
 \bsV(C_H(W)\mid\mathcal F_Y)=Mr_W(1-r_W)
                +O(M^2r_W^2/Y).
\end{equation}
\end{lemma}

\begin{proof}
For a prime $p>Y$, consider the random subset of the full cube
deleted by that prime alone. Each point has deletion probability
$1/p$. Two distinct points in the same vertical column cannot both
be deleted since $p>H$. Two points in different columns are both
deleted with probability $p^{-2}$. Indeed, their horizontal difference
is nonzero modulo $p$, so by \eqref{bs-pn} exactly $p$ horizontal
translations work, with a unique vertical translation for each.

Compare this random subset with one obtained by independent deletions
of probability $1/p$ per point. Under either law the expected number
of ordered pairs of distinct deleted points is at most $H^6/p^2$.
This bounds the probability of multiple deletions and also the sum,
over points, of the differences between the marginal hit probabilities
and the probabilities of hitting just that point. The empty-set
probability follows by subtraction. Thus the total variation distance
is $O(H^6/p^2)$. Couple the two laws by matching their common mass,
independently for each prime. The probability of any mismatch is
$O(H^6/Y)$ by summation.

In the independent model, each point has survival probability $r_W$
and survival decreases with $W$. For a point first deleted at $p$,
draw its uniform variable in the interval between $r_p$ and the
previous survival probability, independently conditional on the
deletion times. These intervals partition $(0,1)$ up to null sets
by Mertens' theorem. Ordering the survivors at $Y$ first, breaking
ties lexicographically in this $\mathcal F_Y$-measurable ordering, and
adjoining further independent uniforms gives the asserted sequence.

For the actual law, the joint survival probability of two survivors
at $Y$ conditional on $\mathcal F_Y$ is $r_W^2$ in different columns.
In the same column it is
\[
 r_W^2\prod_{Y<p\le W}\frac{1-2/p}{(1-1/p)^2}
 =r_W^2\prod_{Y<p\le W}\big(1-(p-1)^{-2}\big)
 =r_W^2(1+O(1/Y)).
\]
Summing covariances proves \eqref{bs-second}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{bs-var}]
If $W\le Y$, Lemma~\ref{bs-proj} suffices since
$t_H(W)\ll(\log H)/H$. Otherwise use total variance.
The conditional mean of $X_H(W)$ given $\mathcal F_Y$ is $X_H(Y)$.
Divide \eqref{bs-second} by $H^4\delta(W)^2$ and take expectations.
The main term gives $t_H(W)(1-r_W)=t_H(W)-t_0$ exactly, while
\eqref{bs-mass} bounds the error by $O(H^2/Y)$. Consequently
\[
 \bsV X_H(W)=\bsV X_H(Y)+t_H(W)-t_0+O(H^2/Y).
\]
Applying Lemma~\ref{bs-proj} at $Y$ completes the proof.
\end{proof}

\section{A functional limit}
We record the elementary probability argument to specify both the
behavior near time zero and the independence in the limit. Take
$T>0$ fixed and let $m=m(H)$ be deterministic with
$m t_0/H^2\to1$. For $t_0\le u\le T$ put
\[
 G_{H,m}(u)=\frac uH\left(\sum_{i=1}^m\bsI_{\{V_i<t_0/u\}}
                             -\frac{m t_0}{u}\right)
\]
and put $G_{H,m}=0$ before $t_0$. We use strict inequalities so
that the sample paths are right continuous.

\begin{lemma}\label{bs-fclt}
$G_{H,m}$ converges in distribution in $D[0,T]$ to standard
Brownian motion.
\end{lemma}
\begin{proof}
A point alive at $u\ge t_0$ survives to $v\ge u$ with conditional
probability $u/v$ given the histories of all the survival indicators
up to $u$. Thus $G_{H,m}$ is a martingale. For $t_0\le\epsilon<T$,
Doob's inequality yields
\[
 \bsE\sup_{u\le\epsilon}|G_{H,m}(u)|^2
 \le 4\bsE|G_{H,m}(\epsilon)|^2
 =4m t_0(\epsilon-t_0)/H^2.
\]

On $[\epsilon,T]$ replace $m$ in the upper limit of the sum by
an independent Poisson variable $K$ of mean $m$, keeping the original
centering and the same infinite sequence of uniforms. The expected
supremum of the absolute change in $G_{H,m}$ is at most
\[
 \frac TH\,\bsE|K-m|\,\frac{t_0}{\epsilon}
 \le\frac{T\sqrt m\, t_0}{H\epsilon}=o(1).
\]
By Poisson splitting the new count has the law of $N((m t_0/u)-)$
as a process, for a rate-one Poisson process $N$. Left limits in
the reversed time variable change the scaled counts by at most $T/H$.

For completeness, on each fixed $[0,A]$ the processes
$L_H(s)=(N(H^2s)-H^2s)/H$ converge to standard Brownian motion $B'$.
Independent increments and the expansion
$H^2(e^{i\theta/H}-1-i\theta/H)\to-\theta^2/2$ give the finite
dimensional limits. On an interval of length $d$ the fourth moment
of the increment is $3d^2+d/H^2$. Doob's fourth moment inequality
on a partition of mesh $d$ with at most $A/d+1$ intervals bounds
the probability of an oscillation greater than $\eta$ within any
one interval by $O_A((d+H^{-2})/\eta^4)$ for $0<d\le1$, after
summing over the partition. Since an interval of length at most $d$
meets at most two consecutive full mesh intervals apart from endpoints,
this implies tightness with continuous limits.

Take $A>2/\epsilon$. The time arguments $m t_0/(H^2u)$ converge
uniformly to $1/u$ on $[\epsilon,T]$. Since convergence in the
Skorokhod topology to a continuous function implies uniform
convergence, we may use a Skorokhod representation on which both
$L_H$ and its left limits converge uniformly almost surely. Composing
the left limits with the decreasing time arguments and multiplying
by $u$ gives the limit $uB'(1/u)$ there.
This continuous centered Gaussian process has covariance $\min(u,v)$.
The bound near zero lets $\epsilon$ decrease to zero, proving the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{bs-bm}]
By Lemma~\ref{bs-proj} and continuity of \eqref{bs-Z},
$X_H(Y)\to Z_\alpha$ in $L^2$. On the coupling event of
Lemma~\ref{bs-thin} we have the identity
\[
 X_H(w_H(t))=X_H(Y)+G_{H,M}\big(t_H(w_H(t))\big).
\]
For each fixed $T>0$ and all sufficiently large $H$,
\[
 \sup_{0\le t\le T}|t_H(w_H(t))-t|\le t_0+T/(Y-1).
\]
In fact each successive grid time is the preceding time multiplied
by $p/(p-1)$ for the next prime $p>Y$. The time substitution therefore
preserves the limit in Lemma~\ref{bs-fclt}.

By \eqref{bs-mass}, $|Mt_0/H^2-1|\le H^{-1/2}$ with probability
tending to one. For every bounded continuous functional on $D[0,T]$,
its expectation for the time-substituted $G_{H,m}$ tends to its
Brownian expectation uniformly over integers $m$ satisfying this
inequality. Otherwise one could choose a contradicting deterministic
sequence in Lemma~\ref{bs-fclt}. Conditioning on $\mathcal F_Y$
therefore gives convergence of the conditional expectations to the
same constant in $L^1$. Multiplying by any bounded continuous
function of $X_H(Y)$ proves joint convergence with independent
limits. The coupling failure probability tends to zero, completing
the proof.
\end{proof}

\section{Initial laws and extreme cutoffs}\label{bs-ex}

\begin{proposition}\label{bs-one}
Write $\mathbf k=[k]$ for the residues of a fixed positive integer
$k$. Define $F_p(z)=p^{-2}\sum_{v\in\bsF_p^2}g_p(v,z)$. Then
\[
 Z_{\mathbf k}=\sum_{j=0}^{k-1}
       \left(\prod_p F_p(U_{p,3}+j)-1\right)
 \quad\text{in }L^2.
\]
Each such initial value is non-Gaussian. When $f_p(x,y)=xy$,
\[
 Z_{\mathbf 1}+1=\prod_p\left(1-\frac{c_p^*(U_{p,3})}{p(p-1)}\right),
 \quad
 c_p^*(s)=
 \begin{cases}p-1 & s=0,\\ -1 & s\ne0.\end{cases}
\]
In this case $Z_{\mathbf k}$ is bounded for each fixed $k$.
\end{proposition}
\begin{proof}
Expanding a finite product through $p\le y$ retains the vertical
Fourier coefficients $\widehat g_p(0,0,c)$ exactly. Thus the product
at $j=0$ minus one is the sum \eqref{bs-Z} for $\mathbf1$ restricted
to $q\mid P(y)$, proving $L^2$ convergence. Shifting $U_{p,3}$ by
$j$ and summing recovers $D_k(a/q)=D_{\mathbf k_q}(a/q)$ at unit
frequencies. The result is bounded below by $-k$ since all finite
products are nonnegative, and its variance is positive by
Theorem~\ref{bs-var}. For $xy$ the fibers at zero and elsewhere have
sizes $2p-1$ and $p-1$ respectively. These give the displayed local
factor and the uniform upper bound $\prod_p(1+1/(p(p-1)))$ for
each product.
\end{proof}

For instance, take $H=P(y)+1$, let $y\to\infty$, and choose
$W=\exp(cH)$ for a fixed $c>0$. The limit of $X_H(W)$ is then
$Z_{\mathbf1}$ plus an independent normal of variance $ce^\gamma$.
This sum cannot be Gaussian, since dividing its characteristic
function by that of the normal would force $Z_{\mathbf1}$ to be
Gaussian. With $H=P(y)$ and the same prescription for $W$ the limit
is centered normal of variance $ce^\gamma$.

\subsection*{Equal variances and different limit laws}
The variance is insensitive to the choice of the local graphs, even
at finite $H,W$, by \eqref{bs-exact}. The following example quantifies
how much information this loses.

\begin{theorem}\label{bs-many}
At the profile $\mathbf1$ the possible values of
$\bsE(1+Z_{\mathbf1})^3$ contain a nondegenerate interval. There are
therefore continuum many different initial laws with the same
variance and the same Brownian increment law.
\end{theorem}

\begin{proof}
Keep $xy$ at $2$. At each odd prime independently of the choices at
the other primes, choose either $xy$ or the quadratic form
$x^2-b_p y^2$ with $b_p$ a nonsquare. The latter also satisfies
\eqref{bs-pn} by taking differences. It is the norm from
$\bsF_{p^2}$, so the fiber at zero has one point and every other
fiber has $p+1$, by cyclicity of the multiplicative group.
Writing
\[
 D_p^*=\begin{cases}
 1/p& U_{p,3}=0,\\
 -1/(p(p-1))& U_{p,3}\ne0 ,
 \end{cases}
\]
the two choices give $F_p(U_{p,3})=1-D_p^*$ and $1+D_p^*$,
respectively. Here
\[
 \bsE D_p^*=0,\qquad
 \bsE (D_p^*)^2=\frac1{p^2(p-1)},\qquad
 \bsE (D_p^*)^3=\frac{p-2}{p^3(p-1)^2}.
\]
The fourth moments of the local factors are $1+O(p^{-3})$.
Independence gives a uniform fourth moment bound for the partial
products. Thus the $L^2$ convergence in Proposition~\ref{bs-one}
also gives convergence of the third moments by uniform integrability.

Changing the choice at $p$ from $xy$ to the norm form increases
the logarithm of the third moment by
\[
 b'_p=\log\frac{\bsE(1+D_p^*)^3}{\bsE(1-D_p^*)^3}
       \sim 2p^{-4}.
\]
For every sufficiently large $p$, the prime number theorem gives
$\sum_{p<q\le 2p,\ q\ {\rm prime}} b'_q\gg p^{-3}/\log p$
which eventually exceeds $b^\prime_p$. Hence every term
of a sufficiently late tail is at most the sum of all later terms.
The subsums of this tail fill the interval from zero to its sum.
Indeed, for a prescribed remainder in the current interval, include
the first term if the remainder exceeds the sum of the later terms.
Otherwise skip it. The remainder stays in the next interval, whose
length tends to zero. Exponentiation gives the claim.
\end{proof}

The support can also change. Using norm forms at every odd prime
gives $1+Z_{\mathbf1}$ an infinite essential supremum. The event
$U_{p,3}=0$ for all odd primes up to $y$ has positive probability.
On that event the product is at least
\[
 \tfrac12\prod_{3\le p\le y}(1+1/p)
             \prod_{p>y}(1-1/(p(p-1))),
\]
which tends to infinity. The bound passes to the limit by $L^2$
convergence. The example with $xy$ in Proposition~\ref{bs-one} has bounded support.

\subsection*{The terminal count}

\begin{corollary}\label{bs-phases}
Take $H,W\to\infty$. If $[H]\to\alpha$ and $t_H(W)\to t<\infty$,
then $X_H(W)$ converges in law to $Z_\alpha+B(t)$ with the
independence in Theorem~\ref{bs-bm}. If $t_H(W)\to\infty$, put
$\mu=H^3\delta(W)$. Then, without any residue assumption,
\[
 \begin{aligned}
 \frac{C_H(W)-\mu}{\sqrt{\mu}}&\Longrightarrow
         \mathcal N(0,1) &&\text{if }\mu\to\infty,\\
 C_H(W)&\Longrightarrow\operatorname{Poisson}(\lambda)
                     &&\text{if }\mu\to\lambda\in[0,\infty).
 \end{aligned}
\]
\end{corollary}
\begin{proof}
For bounded limiting time, use Theorem~\ref{bs-bm} at the grid
time $t_H(W)$ when $W\ge Y$. For $W<Y$, the time tends to zero
and Lemma~\ref{bs-proj} applies directly.

For divergent time we have $W>Y$ eventually and
$r_W=t_0/t_H(W)\to0$. By Lemma~\ref{bs-thin} we may use a
conditional binomial count with parameters $M,r_W$. Its conditional
mean satisfies
\[
 Mr_W=\mu(1+X_H(Y)/H),\qquad
 \frac{Mr_W-\mu}{\sqrt\mu}=\frac{X_H(Y)}{\sqrt{t_H(W)}}.
\]
The last expression tends to zero in $L^2$. For $\mu\to\infty$
the conditional variance divided by $\mu$ tends to one in probability.
The binomial central limit theorem therefore gives the claimed normal
limit. For bounded convergent $\mu$ the binomial Poisson limit applies
since $Mr_W\to\lambda$ in probability. In each case the conditional
characteristic functions converge in probability to the stated limit
by the deterministic binomial theorem along almost surely convergent
subsequences of the parameters, and boundedness permits averaging.
\end{proof}

\subsection*{AI assistance}
OpenAI Codex (GPT-6) generated the principal arguments and most of the text. It was also used to search the literature, check the proofs in a separate pass and prepare the manuscript. The new results here have not been formally verified in Lean.

\end{document}